\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[hmargin=26mm,vmargin=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\PiO}{\Pi^0_1}
\newcommand{\SiT}{\Sigma^0_2}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\free}[1]{P_{#1}}
\newcommand{\tr}[2]{T_{#1\to #2}}

\title{One linear equation in two variables:\\formal and convergent solvability spectra}
\author{An Ju}
\date{January 4, 2027}
\begin{document}
\maketitle
\begin{abstract}
We classify, simultaneously, the sets of natural parameters for which
a polynomial linear equation with variable restrictions has a formal
solution and a convergent solution. Exactly the nested pairs consisting
of a co-computably enumerable set and a $\Sigma^0_2$ subset occur.
One scalar equation suffices: finitely many unknown series in $x$ alone
or $y$ alone, and a single unrestricted series in $(x,y)$. The parameter
varies just one polynomial coefficient affinely. The formal solution,
when it exists, is unique. A homogeneous variant realizes every nested
pair of $\Sigma^0_2$ sets for nonzero solutions. We also give a
decision boundary for finite collections of allowed linear projections
in the plane. The obstruction is local to the origin; the constructed
inhomogeneous equations admit rational regular solutions at all
points other than the origin.
\end{abstract}

\section{Where decidability fails}

Let $k=\R$ or $\C$. A formal solution uses power series at zero;
a convergent solution uses series with a positive radius in some
polydisc. For a prescribed linear space of forms, or \emph{view},
an unknown may use only a basis of those forms as variables. The
zero view gives constants. Coefficient data and views are rational.
The equations are linear in the unknowns, with polynomial coefficients.
There is no differentiation, substitution operator or constraint on the
coefficient alphabet in the final input.

For an earlier formal--convergent gap with separated variables and polynomial coefficients, see Becker \cite{Becker} and \cite[Lemma~5.1 and Example~5.5]{Rond}.
Here is a small example of the difference between the two rings:
\[
 f(x)-g(y)=(y-x)H_1(x,y),\qquad
 f(x)-xg(y)-1=(y-2x)H_2(x,y).
\]
Evaluation on the two lines forces $f=g$ as one-variable series and
$f(t)=1+t f(2t)$. Thus $[t^n]f=2^{n(n-1)/2}$.
The formal quotients exist by division along the lines and are unique;
the series does not converge. The point of this paper is that the
gap can encode an entire level of the arithmetical hierarchy.

Write $\N=\{0,1,\ldots\}$. A set of parameters $M\in\N$ is $\PiO$
if membership is given by $\forall s\,U(M,s)$, and $\SiT$ if it is
given by $\exists e\,\forall j\,R(M,e,j)$, with total computable
predicates on natural numbers. For a computably specified family
of finite systems its \emph{spectra} are the sets $S,T$ of parameters
giving formal and convergent solvability respectively.

\begin{theorem}\label{thm:spectra}
The possible spectra are precisely
\[
                   S\in\PiO,\quad T\in\SiT,\quad T\subseteq S .
\]
Every pair is realized over both fields by the same equation
\begin{equation}\label{eq:single}
 \sum_{i=1}^u A_i(x,y) f_i(x)
 +\sum_{j=1}^v B_j(x,y) g_j(y)
 +D(x,y) H(x,y)=P(x,y),
\end{equation}
with integer polynomials, except that $A_1$ is replaced by
$A_1+M A_*$ for another fixed integer polynomial.
The linear operator is injective on formal tuples for each $M$,
so there is at most one formal solution. One may take
$D$ to be a product of distinct factors $y-cx^m$ with $c,m$ positive
integers. For all $M$ there are rational regular solutions at every
other point, in the sense of germs there.

For homogeneous systems, taking \emph{nonzero} solutions instead,
the possible pairs are precisely $T\subseteq S$ with both sets
$\SiT$. The same shape \eqref{eq:single} with $P=0$ suffices,
with formal kernel of dimension at most one.
\end{theorem}

Thus even on a family with a unique formal solution at every parameter,
convergence can be $\SiT$-complete. In contrast the formal existence
test can be $\PiO$-complete even when every existing solution is
convergent. Completeness here is for computable many-one reductions.

\begin{theorem}\label{thm:plane}
Fix a finite set of permitted rational views in two variables. Allow
arbitrarily many equations and copies of these views. For ordinary
inhomogeneous existence, both problems are decidable and equivalent
unless the full plane and two distinct lines are permitted. In that
case both hardness results of Theorem~\ref{thm:spectra} hold.
\end{theorem}

\paragraph{Context.}
The chain case is related directly to linear nested Artin approximation
\cite[Theorem 3.1]{CPR}. Compare also the analytic-coefficient examples
discussed in \cite{ACHK}; our inputs have polynomial coefficients
but allow incomparable views. The companion \cite{AV} treats
fraction fields and generic centers. Indeed, in the fraction field
\eqref{eq:single} with $D\ne0$ is solvable just by division.
Here \emph{regularity} of the quotient enforces a list of equations.

The use of arithmetic dynamics to encode computation goes back to
Conway \cite{Conway}; Burckel \cite{Burckel} already derived
undecidability results for functional equations from congruential
functions. For decision problems about power series solutions of
differential equations see Denef and Lipshitz \cite{DL,DL2}.
Our intermediate systems use several monomial substitutions,
sections of series and a dilation, not the single-base linear Mahler
equations treated algorithmically in \cite{Mahler}. The distinctions
we emphasize are the simultaneous spectra, fixed polynomial pencil
with a single full-view slot, and uniqueness in the inhomogeneous
construction. We do not claim priority for simulation by series
or for the underlying undecidability principles.

\section{Upper bounds and positive cases}

\paragraph{Finite tests.}
For formal solvability test all total-degree truncations by rational
linear algebra. These are necessary and jointly sufficient. The
coefficient equations have finite support in the unknown coefficients.
Every finite subsystem occurs in a sufficiently long truncation,
since multiplication and linear substitution do not lower order.
Finite consistency makes the assignment of right sides on the row
span a well-defined linear functional. Extend to the full finitely
supported space and read its values on the unit vectors. This even
gives a rational-coefficient formal solution. Hence $S\in\PiO$.

For convergence ask whether there exists an integer $C\ge1$ such
that every truncation has a real solution with coefficients in degree
$n$ bounded in absolute value by $C^{n+1}$. These finite rational
linear inequalities are decidable. For fixed $C$ take a product
of the compact coefficient intervals: the closed constraints have
the finite intersection property. A solution in the product converges,
and conversely a convergent tuple satisfies such a bound by absolute
convergence on a smaller polydisc. Taking real parts suffices for
complex solutions. This gives $T\in\SiT$. For nonzero homogeneous
solutions, existentially choose a slot and multi-index and normalize
that coefficient to one before testing. This gives $\SiT$ in both
cases.

\paragraph{No full view.}
Group unknowns on each distinct line and write the system as
$\sum_i q_i=b$, where $q_i=A_i(x,y)u_i(t_i)$, with $t_i$ generating
the line. Treat the constants as scalar parameters on the right.
Let $d\ge0$ bound all input degrees, and let $l\ge1$ be the number
of lines (with none the problem is finite). For a fixed $i$, choose
for each other line a nonzero direction killing it, and take also
one direction not killing $t_i$. Apply the product of their
$(d+1)$-st directional powers. It kills all other terms and the
right side, hence kills $q_i$. Its order is $r=l(d+1)$.
In coordinates $(t_i,z)$ this operator has a nonzero pure
$\partial_{t_i}^r$ term. Every homogeneous part of $q_i$ has
$z$-degree at most $d$. In degree $n\ge r+d$, the highest nonzero
$z$ term would survive by its pure derivative, which cannot cancel.
Consequently all $q_i$ are polynomials of bounded degree.

Use unknown coefficients for those polynomials and impose their sum.
Equating powers of $z$ for each block leaves a univariate polynomial
matrix system with right side linear in finitely many scalar parameters.
Smith reduction over $\Q[t_i]$ makes regular solvability a finite
linear test: zero rows must vanish and nonzero diagonal entries
require divisibility by the corresponding power of $t_i$ at zero.
Whenever possible this gives convergent rational solutions.

\paragraph{At most one line with a full view.}
Use it as the $x$-axis of forms, or choose any such axis if there
is none. Given formal feasibility, first take a rational-coefficient
formal solution as above and freeze its constant slots. The linear
nested approximation theorem \cite[Theorem 3.1]{CPR}, with scopes
one and two, gives an algebraic power series solution over $\Q$
in those scopes. We explain explicitly why this yields an enumerable
positive certificate, alongside the negative truncation test.

Each algebraic univariate slot $f$ can be presented as
$p(x)+x^N z(x)$ with a polynomial $p$ and an implicit equation
$Q(x,z)=0$ having prescribed rational initial value and nonzero
$Q_z$ there. Indeed take a separable polynomial equation $F(x,f)=0$
with $h=\ord_x F_z(x,f)$ finite. Truncate below $N>h$ to get $p$.
In $F(x,p+x^N Z)$ every coefficient is divisible by $x^{N+h}$
by Taylor expansion at $f$, and after division the derivative in $Z$
at zero has nonzero constant coefficient. The required root is
$(f-p)/x^N$.

Enumerate these finite data and constants. In the polynomial ring
on $x,y$ and the implicit variables, quotient by their implicit
equations and localize at the specified rational point. Completion
is $\Q[[x,y]]$ by the implicit equations. The remaining full-view
linear system solvable in the completion is solvable in the local
ring: apply faithful flatness \cite{Flat} to the class of its right
side in the cokernel. Such solutions are enumerable by fractions
with denominators nonzero at the point, clearing denominators and
certifying equality modulo the implicit equations after multiplying
by a further element nonzero there. Dovetail all searches. Conversely
the implicit functions converge and such fractions supply an actual
solution. This proves the positive cases of Theorem~\ref{thm:plane}.

\section{Compiling substitutions into one equation}

We first work with a finite linear system in univariate series $u(t)$.
Allow polynomial multipliers, terms $u(t^m)$ for positive integers
$m$, and $u(2t)$. Nested operations will always be flattened by
naming intermediate series. Zero constant term can be imposed by
$u=t v$ with a fresh $v$, which is uniquely determined. For $p\ge2$
the sections $u_{[p,r]}$ are defined by one equation
\begin{equation}\label{eq:section}
 u(t)=\sum_{0\le r<p}t^r u_{[p,r]}(t^p).
\end{equation}
Thus $[t^n]u_{[p,r]}=[t^{pn+r}]u$, so sections are unique and
preserve convergence. Do not impose zero constant on arbitrary
sections. Write
\[
  \tr{p}{q}u=u_{[p,0]}(t^q),\qquad
  \free{p} u=u-\tr{p}{p}u.
\]
The first transports the coefficient at $pn$ to $qn$, discarding
the rest; the second keeps the indices not divisible by $p$.
All operations are imposed by finite linear systems.

\begin{lemma}\label{lem:pack}
Such a system with integer polynomial data can be compiled into one
equation \eqref{eq:single}, preserving solutions bijectively in each
ring. A single occurrence of $M$ multiplying one named unknown in
an ordinary univariate row gives parameter dependence in only one
polynomial coefficient.
\end{lemma}
\begin{proof}
Represent the series by $x$-slots. To set $v(t)=u(a t^m)$ introduce
a fresh $y$-slot $w$ and impose
\[
 w(y)-u(x)\equiv0\pmod{y-cx},\qquad
 w(y)-v(x)\equiv0\pmod{y-ca x^m}.
\]
Here $(a,m)=(1,m)$ with $m>1$, or $(2,1)$. Choose positive integers
$c$ successively so all graphs are distinct, avoiding finitely many
collisions. The first determines $w(y)=u(y/c)$, the second then
forces the required $v$. Each remaining ordinary univariate row is
imposed modulo its own fresh $y-cx$, since it involves $x$ alone.
Evaluation along a graph is onto the corresponding one-variable ring,
with kernel generated by the graph factor: change the last coordinate
to $y-ca x^m$. This works formally and analytically.

Write the rows as $C_i\equiv0\bmod D_i$, let $D=\prod_i D_i$ and
impose, with a single new unrestricted unknown,
\begin{equation}\label{eq:pack}
                \sum_i (D/D_i) C_i +D H=0.
\end{equation}
Along the $i$-th graph the other terms vanish, and $D/D_i$ evaluates
to a nonzero series in a domain. Hence $C_i$ vanishes there. Conversely
take $H=-\sum_i C_i/D_i$, necessarily unique. No comaximality
is required. All auxiliary copies are uniquely specified and send
zero data to zero in the homogeneous case.
\end{proof}

\section{Selecting a monomial by one scalar}

Using $t^{3^M}$ as an input would vary the degree. We instead produce
this series by a fixed system with a unique solution, including its
auxiliary variables. We allow a general source $L$ supported on
positive indices coprime to $30$; the ordinary case is $L=t$.

\paragraph{A valuation multiplier.}
For a series $u$ supported on positive indices not divisible by $5$,
use zero-constant series $W,V,X$ to define $A u$ by
\begin{equation}\label{eq:val}
 W=u+\tr{3}{5}W,\quad V=\tr{3}{5}(V+W),\quad
 X=\free{3}V+\tr{5}{3}X,\quad Au=\free{5}X .
\end{equation}
On the chain $3^{e-i}5^i m$, $0\le i\le e$, $\gcd(m,15)=1$,
the first recurrence copies $u_{3^e m}$ forward, the second gives
$i u_{3^e m}$, and the third copies the terminal value backwards.
Here and below subscripts on coefficients denote ordinary powers.
All positive indices lie on unique such chains. Thus the solution
is unique and $(Au)_n=v_3(n)u_n$ for $n>0$. For bounded input
coefficients all auxiliaries grow at most logarithmically in the
index, hence converge. We need no convergence assertion for general
inputs.

\begin{lemma}\label{lem:seed}
There is a fixed univariate system with just one occurrence of the
parameter, in a row $w=M z$, which for given $L$ has a unique formal
solution, with output $f(t)=L(t^{3^M})$. For polynomial $L$ the
whole solution is convergent.
\end{lemma}
\begin{proof}
Require zero constants on $b,f,g$, and impose
\begin{equation}\label{eq:seed}
 \begin{aligned}
 b(t)&=L(t)+b(t^3), & f&=\free{2} f=\free{5} f,\qquad g=\free{5}g,\\
 Af-Mf&=0, & Ag-Mg&=f-b+g(t^2).
 \end{aligned}
\end{equation}
Use separate copies of \eqref{eq:val} for $f,g$. To put $M$ in a
single row, take $z(t)=f(t^2)+t g(t^2)$ and $w=M z$, replacing
$Mf,Mg$ by $w_{[2,0]},w_{[2,1]}$ respectively.

The first equation sums $L(t^{3^i})$ over $i\ge0$. Analyze indices
$n=3^e2^j m$, $\gcd(m,30)=1$. Fix $e,m$ and write $f_j,g_j$
temporarily for the corresponding coefficients. We have $f_j=0$
for $j>0$, $(e-M)f_j=0$, and
\[
       (e-M)g_j=f_j-\mathbf1_{j=0}L_m+g_{j-1},
                   \qquad g_{-1}=0.
\]
At $e=M$ the first row $j=0$ forces $f_0=L_m$, and the row
$j+1$ forces $g_j=0$ for \emph{every} $j\ge0$. This last constraint
removes the usual free coefficient at resonance.
For $e\ne M$ we have $f_j=0$ and
$g_j=-L_m/(e-M)^{j+1}$. All rows at multiples of $5$ vanish.
These formulas prove existence, uniqueness and the output assertion.
For polynomial $L$ the coefficients of $b,f,g$ are bounded, so
\eqref{eq:val} and all further auxiliary definitions preserve convergence.
\end{proof}

\section{Encoding a computation and testing convergence}

We give the construction to specify exactly where computability
enters. A finite deterministic counter program uses nonnegative
registers, finitely many states and three kinds of instruction:
increment and jump, branch on zero with decrement on the positive
branch, and halt. A jump with no change is also convenient.
These programs with finitely many registers can run any fixed
effective procedure on natural inputs. Indeed use two stacks for
a Turing tape, with the scanned symbol in finite control. In a
fixed base larger than the alphabet size, use nonzero symbol digits,
empty stack zero and top digit least significant. Push multiplies
by the base and adds a digit; pop uses quotient and remainder and
reads blank on empty. Both operations use decrement loops, transfer
through a spare register and finite control for residues. Initial
counters can likewise write a delimited unary input. This explains
the machine convention without needing a bound on the number of
registers.

\subsection{Visits}

Choose distinct odd register primes $p_i$, with $p_1=3$, and an
odd clock prime $B$ larger than all of them. Encode a run starting
with $M$ in the first register and zero elsewhere by the indices
\begin{equation}\label{eq:orbit}
               n_s=B^s\prod_i p_i^{c_i(s)}
\end{equation}
at instruction time $s$, where $c_i(s)$ is the register content.
Thus the initial monomial is the output of Lemma~\ref{lem:seed}
for $L=t$. In state $q$ use a zero-constant series $F_q$.
Equate each $F_q$ to the initial monomial if $q$ is the start state
(zero otherwise), plus the sum of all incoming contributions below.
For an instruction at $q$ write $F=F_q$.
\begin{itemize}
\item A jump sends $F(t^B)$ to its target. An increment at prime $p$
sends $F(t^{Bp})$.
\item A test at $p$ sends $F_{[p,0]}(t^B)$ to the decrement target
and
$\sum_{r=1}^{p-1} t^{Br} F_{[p,r]}(t^{Bp})$
to the zero target.
\item A halt sends nothing.
\end{itemize}
These equations have a unique formal solution. From a positive
index $n$, the new index is $Bn$, $Bpn$, or $Bn/p$ when $p\mid n$.
Each is strictly larger even on indices that do not encode the run.
Thus, after interpreting the uniquely determined sections, the
equations are triangular in positive degree. Each coefficient has
only finitely many possible incoming terms. Direct substitution
gives the solution: one at each visited state and index, zero
elsewhere. In fact the test $p\mid n_s$ detects a positive counter,
and the clock distinguishes times. All these series converge.
Imposing $F_{\rm halt}=0$ is therefore equivalent to nonhalting.

\subsection{A second clock}

Designate a state visited once per output event. Use its series $G$.
The issue is to force divergence on infinitely many events but not
on any finite sequence of them. Add one zero-constant series $h$ with
\begin{equation}\label{eq:clock}
       h(t)=G(2t)+h_{[B,0]}(t^2),\qquad
       h_n=2^n G_n+\mathbf1_{2\mid n} h_{Bn/2}
                          \quad(n\ge1),
\end{equation}
omitting the last term for odd $n$. The index in the last term
increases, but its $2$-adic valuation strictly decreases. This
gives unique formal coefficients. Because $G$ is supported on odd
indices, for $m$ odd one has the exact identity
\begin{equation}\label{eq:hit}
                   h_{2^s m}=2^{B^s m}G_{B^s m}.
\end{equation}
A single event at $B^s m$ with $B\nmid m$ contributes at just
$s+1$ indices $2^j B^{s-j}m$, $0\le j\le s$. For finitely many
events $h$ is a polynomial. For events at unbounded times $s$,
the $(2^s m)$-th roots of absolute coefficients reach
$2^{(B/2)^s}$, excluding convergence. All statements concern
germs, so shrinking a positive radius under dilation is harmless.

\subsection{Realizing the two predicates}

Fix presentations $S=\{M:\forall s\,U(M,s)\}$ and
$T=\{M:\exists e\,\forall j\,R(M,e,j)\}$ with $T\subseteq S$.
At stage $s=0,1,\ldots$ halt if $U(M,s)$ fails. Otherwise compute
\begin{equation}\label{eq:stage}
  d_s=\min\big(\{e\le s:\ \forall j\le s,\ R(M,e,j)\}
                                      \cup\{s+1\}\big).
\end{equation}
For $s>0$ emit one event if $d_s>d_{s-1}$. Use a distinguished
jump state for the event, not used elsewhere. The sequence on a
nonhalting run is nondecreasing: a failed candidate never returns.
It is eventually constant precisely when there is a permanent
witness. Indeed such a witness eventually bounds it, while an
eventual constant passes every test. The predicates are total, so
each stage reached either halts as specified or finishes in finite
time. Stage numbers and instruction times need not agree.

Use the visit equations, the halt constraint and \eqref{eq:clock}.
Failure of $S$ rules out a formal solution. On $S$ the formal solution
is unique, and all components converge exactly when $M\in T$:
the only potential failure before introducing auxiliary copies of
$h$ and its sections is $h$ itself. Apply Lemma~\ref{lem:pack}.
The homogeneous difference system has zero source $L$, hence zero
selector output and zero auxiliaries. Triangularity forces the visit
and clock series to vanish too, and the zero quotient is unique.
Thus the operator is injective even at parameters with no solution.
This proves the inhomogeneous realization. Two different permitted
lines may be used as coordinates by a rational change of basis,
proving the remaining case of Theorem~\ref{thm:plane}.

\paragraph{The singular point is isolated.}
Use $b(t)-t-v(t)=0$ with $v(t)=b(t^3)$ as the only row with a
nonzero right side. In the compilation let its factor be $D_*=y-cx$.
Away from this line set all axis slots to zero: in the formula
$H=-\sum C_i/D_i$ only the seed term is needed.
At any nonorigin point on this line set $b(x)=x$ and all other
axis slots to zero. The seed residual is identically zero.
Every other row involving $b$ directly is on a \emph{different
linear graph}: use the master $b$ only in ordinary rows and in
the first copy row, not as the target of a substitution. All these
denominators are units at the point. Omit identically zero residuals.
The resulting $H$ is rational regular there, as claimed.

\section{Nonzero solutions of homogeneous equations}

Now let $T\subseteq S$ both be $\SiT$. Write
$S=\{M:\exists e\ \forall j\,U(M,e,j)\}$, with the previous
presentation of $T$ unchanged. The machine takes two inputs $M,e$.
It checks $U(M,e,s)$ for its halt rule and uses \eqref{eq:stage}
with $M$ alone for its events. A homogeneous system must allow a
witness $e$ to be chosen without requiring a series to be a monomial.
We allow superpositions but keep distinct computations separate.

Write $p$ for the second register prime. Choose fresh odd primes
$a,r$, disjoint from the register primes, $B$, and $2,3,5$.
Use a free zero-constant series $C$ whose allowed positive indices
are precisely $r^e d$ with $d$ coprime to $r,a,2,3,5,B$ and all
register primes. This means zero outside the indicated set, imposed
by projecting away multiples of each forbidden prime other than $r$.
Introduce
\begin{equation}\label{eq:lanes}
              Z=C+\tr{r}{ap}Z,\qquad L=\free{r} Z,
                   \qquad Z(0)=0 .
\end{equation}
The first equation uniquely determines $Z$ by descent in $v_a$
when computing coefficients. A source coefficient $\gamma$ at
$r^e d$ travels to $a^e p^e d$ in $L$, including the case $e=0$:
the successive indices are $r^{e-i}(ap)^i d$ for $0\le i\le e$.
They determine $e,i,d$ uniquely. We may and do choose $p\ne5$,
so $L$ satisfies the source restriction in Lemma~\ref{lem:seed}.

The selected monomial for this coefficient is now at
$3^M p^e a^e d$. The factor $a^e d$ is an immutable label.
At time $s$ the run has index
\[
               B^s a^e d \prod_i p_i^{c_i(s)}
\]
and coefficient $\gamma$. The part prime to $B$ and the register
primes recovers $a^e d$, and hence $e,d$. The $B$-valuation gives
$s$. Consequently even if the machine erases its inputs, no two
visits from distinct sources can cancel. This superposition is a
well-defined formal solution of the visit recurrence before the
halt constraint, either by the index description or by triangularity.

With zero $C$ all slots are forced to zero, including the packed
quotient. Any nonzero source coefficient in a formal solution
must therefore correspond to a witness for $S$, by the halt constraint.
One monomial for a successful witness suffices conversely.
If $M\notin T$, every such surviving run has infinitely many
events. For one fixed nonzero $\gamma$, \eqref{eq:hit} holds without
interference, since all event indices are odd and distinct. The
coefficient roots along that run are
$|\gamma|^{1/(2^s m)}2^{(B/2)^s}$ with $m$ the odd index factor
left after removing $B^s$. They are unbounded. If $M\in T$, take
a single successful source monomial; $Z,L$ are polynomials, all
selector and visit variables converge, and $h$ is a polynomial.
All equations are now homogeneous, and Lemma~\ref{lem:pack}
preserves nontriviality. This completes Theorem~\ref{thm:spectra}.

\subsection{An optional one-dimensional kernel}

In fact we can require the formal kernel to have dimension at most
one at every parameter. First make the witness for $S$ unique.
Encode by a natural number the least successful candidate and, for
each smaller candidate, its least failing test index. Use a canonical
injective tuple coding with decidable range. Validity of the finite
failure data is decidable; success of the chosen candidate still
uses a universal test. Thus the new witness is unique when it exists.

It remains to exclude the extra factor $d$ in $r^e d$. Choose fresh
primes $\alpha,\beta,\ell$, distinct from each other and all previous
primes, and forbid them also in $C$. We describe a linear filter that
does not assume the ability to test support on a lacunary sequence.
If $p,q$ are coprime integers greater than one with $p$ prime and
$q$ a power of a different prime, use the terminal operation
\[
    Y=U+\lambda\tr{p}{q}Y,\qquad Y(0)=0,\qquad
                \text{output } \free{p}Y
\]
on zero-constant series. This has a unique solution by descending
the valuation at a prime dividing $q$ in the coefficient recursion.
On a monomial of index $p^k m$, $p\nmid m$, the output index is
$q^k m$ and the coefficient is multiplied by $\lambda^k$.
Compose the terminal operation $\alpha\to\beta^r$ of weight
$\lambda$ with $\beta\to\alpha$ of weight one, calling the result
$L_\lambda$. On indices $\alpha^k m$ with $m$ prime to $\alpha\beta$
it replaces $k$ by $rk$ and multiplies the coefficient by
$\lambda^k$. It preserves the $\ell$-valuation.

Use zero-constant auxiliaries
\begin{equation}\label{eq:filter}
\begin{aligned}
 F&=2C(t^\alpha)+\tr{r}{\ell} L_{2^{r-1}} F,\\
 J&=C(2t^\alpha)+\tr{r}{\ell} L_1 J,\qquad
               \free{r}F=\free{r}J .
\end{aligned}
\end{equation}
Name $C(2t)$ before substituting $t^\alpha$. The first two equations
are triangular in the $\ell$-valuation. Each coefficient of a terminal
operation depends on just finitely many input coefficients, by the
same valuation descent, so this argument also applies to infinite
series. From $n=r^e d$ the two recurrences send the source coefficient
after $j$ moves, $0\le j\le e$, to
$r^{e-j}\ell^j\alpha^{r^j}d$, with respective multipliers
$2^{r^j}$ and $2^n$. The first formula starts at $2$ and accrues a
factor $2^{(r-1)r^j}$ on the next move. Terminal indices are distinct
for different $(e,d)$. Thus the last equality allows a nonzero
coefficient only for $d=1$, and then always holds.
All filter auxiliaries for a monomial input are polynomials, since
each transfer and the outer iteration then take only finitely many
steps. The unique-witness construction now gives either the zero
kernel or one formal line, with exactly the same two spectra and
still only simple graph factors. Impose the filter before packing.

\section{Uniformity and scope}

\begin{corollary}\label{cor:universal}
One fixed pencil for each of the two versions of
Theorem~\ref{thm:spectra} suffices to realize all its pairs by
restriction to arithmetic progressions of the parameter.
\end{corollary}
\begin{proof}
Use the standard effective enumeration of programs. For $\PiO$,
test that a given program on input $M$ has not halted by step $s$.
For $\SiT$, test that for some $e$ a program on $(M,e)$ never
halts. These presentations are universal by searching for failed
tests in the definitions. Encode a pair of program indices by $i$
and use the positive parameter $N=2^i(2M+1)$. Decode $i,M$ before
running the bounded tests; take both sets empty at zero. Intersect
the second predicate with the first to ensure nesting on all codes.
This keeps the second predicate $\SiT$ by pairing witnesses when
necessary. Apply the theorem to this single pair. On every code for
an already nested pair the intersection has no effect.
\end{proof}

In particular there is no computable function of the parameter
bounding how far one must check jets to detect all failures of
formal existence for the universal inhomogeneous pencil. Otherwise
the finite tests would decide the complement of the halting problem.
These conclusions do not concern a fixed truncation or claim that
every singular equation is hard. A different presentation with
several equations can even use affine-linear coefficients in $x,y$:
name successive products of each unknown by coordinates in fresh
full-view slots. For the right side start with a full-view slot
forced to equal one when needed. These definitions are unique.

\paragraph{Verification scope.}
The accompanying Lean modules cover local parts of the graph packing,
selector, coefficient flow, event criterion and growth obstruction.
They do not formalize the two series rings, the full compilation
from computable predicates or the classification end to end.
The accompanying programs check finite examples only.

\paragraph{Provenance and reproducibility.}
OpenAI language models developed the arguments, assisted with literature searches and drafted the text. Separate AI reviews checked the mathematics. This preprint has not undergone human peer review.
The \href{https://github.com/JA20261201/MATH/tree/6413d78b57686aeaa1c2fbdda1dffbc9e7e263bb/publications/2027-01-03/groups/SingularViews}{versioned verification package}
contains local Lean proofs with explicit inputs and finite Python checks, not a formalization of the entire manuscript. The statements and proofs are unchanged from the source in that package.


\begin{thebibliography}{99}
\small\raggedright
\bibitem{ACHK} M. E. Alonso, F. J. Castro-Jim\'enez, H. Hauser and C. Koutschan,
\href{https://arxiv.org/abs/1804.08160}{Echelons of power series and Gabrielov's counterexample to nested linear Artin approximation}.
\bibitem{Becker} J. Becker,
\href{https://doi.org/10.1007/BF01370664}{A counterexample to Artin approximation with respect to subrings},
Math. Ann. 230 (1977), 195--196.
\bibitem{Rond} G. Rond,
\href{https://doi.org/10.5427/jsing.2018.17g}{Artin approximation},
J. Singul. 17 (2018), 108--192.
\bibitem{Burckel} S. Burckel,
\href{https://doi.org/10.1016/0304-3975(94)90136-8}{Functional equations associated with congruential functions},
Theoret. Comput. Sci. 123 (1994), 397--406.
\bibitem{CPR} F. J. Castro-Jim\'enez, D. Popescu and G. Rond,
\href{https://arxiv.org/abs/1511.09275}{Linear nested Artin approximation theorem for algebraic power series}.
\bibitem{Mahler} F. Chyzak, T. Dreyfus, P. Dumas and M. Mezzarobba,
\href{https://arxiv.org/abs/1612.05518}{Computing solutions of linear Mahler equations}.
\bibitem{Conway} J. H. Conway,
\href{https://gwern.net/doc/cs/computable/1972-conway.pdf}{Unpredictable iterations},
Proc. 1972 Number Theory Conference, University of Colorado, Boulder, 49--52.
\bibitem{DL} J. Denef and L. Lipshitz, Power series solutions of algebraic
differential equations, Math. Ann. 267 (1984), 213--238.
\bibitem{DL2} J. Denef and L. Lipshitz,
\href{https://doi.org/10.2307/2274755}{Decision problems for differential equations},
J. Symbolic Logic 54 (1989), 941--950.
\bibitem{Flat} The Stacks Project Authors,
\href{https://stacks.math.columbia.edu/tag/00MC}{Completion for Noetherian rings}, Tag 00MC.
\bibitem{AV} \href{https://github.com/JA20261201/MATH/tree/a2113e99b70281534da5b581d105b5d600ed3424/publications/2027-01-03/groups/AnalyticViews}{One basis for all linear views of meromorphic germs},
companion research manuscript, not peer-reviewed.
\end{thebibliography}
\end{document}